\documentclass[11pt]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[title]{appendix}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,pdfauthor={Peter Graham},pdftitle={Veronese varieties through general points in every dimension and degree}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\PP}{\mathbb{P}}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\Sym}{Sym}
\title{Veronese varieties through general points in every dimension and degree}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 2, 2026\\[2pt] \small Zenodo archive: \url{https://doi.org/10.5281/zenodo.24786604}\\
\small \href{https://github.com/6/clank-lab/tree/veronese-interpolation-v1/results/veronese-interpolation/checks}{Computer checks}\\
\small \href{https://github.com/6/clank-lab/tree/veronese-interpolation-v1/results/veronese-interpolation/lean}{Lean development}}
\begin{document}
\maketitle
\begin{abstract}
Fix integers $n,d\ge1$ and put $M=\binom{n+d}{d}$. The $d$-uple Veronese embedding maps $\PP^n$ to $\PP^{M-1}$ by all monomials of degree $d$. Over an algebraically closed field of characteristic zero, we prove that $M+n+1$ general points of $\PP^{M-1}$ lie on the image of this embedding under some projective linear transformation, and on only finitely many such images. This answers Question 7.6 of Aaron Landesman and Anand Patel, who asked whether Veronese varieties satisfy interpolation. For rational normal curves the answer is classical. Arthur Coble proved in 1922 that nine general points of $\PP^5$ lie on four quadratic Veronese surfaces. Landesman and Patel proved that thirteen general points of $\PP^9$ lie on a cubic Veronese surface, and Anand Deopurkar and Patel proved that they lie on exactly 4246. Ray Shang proved, over the complex numbers, that quadratic Veronese varieties of odd dimension satisfy interpolation, with a lower bound for their number. We do not determine the number in general. Our configuration of points is a natural lattice of Chung and Yao together with $n+1$ further points; the two parts are contact star configurations in the sense of Carlini, Catalisano, Favacchio and Guardo. We give explicit nonzero weights for a linear relation among the values of forms of degree $d+1$ at these points, and use it to show that at this configuration, moving the points along the Veronese variety and moving the variety by linear transformations together realize every first-order motion of the points. Lean checks this surjectivity for the affine map sending an invertible matrix and $M+n+1$ vectors to the transformed Veronese images of the vectors, from three properties of the configuration that the paper proves in writing, and exact computations check the configuration in small cases.

This work has not yet been reviewed by experts. The proofs, computations, Lean formalization, code and text were produced by AI models from OpenAI and Anthropic, working under the author's direction.
\end{abstract}

\section{Introduction}
A classical fact says that $d+3$ general points of $\PP^d$ lie on a unique rational normal curve, the image of $\PP^1$ under the $d$-uple Veronese embedding followed by a projective linear transformation. Landesman and Patel asked for the analogue for every Veronese variety \cite[Question~7.6]{lp}:
\begin{quote}
Does the image of the $r$-Veronese embedding $\PP^n\to\PP^{\binom{n+r}{r}-1}$ satisfy interpolation? That is, is there a Veronese embedding containing $\binom{n+r}{r}+n+1$ general points in $\PP^{\binom{n+r}{r}-1}$?
\end{quote}
We write $d$ for their $r$. Throughout, $K$ is an algebraically closed field of characteristic zero, their standing convention \cite[\S1.6]{lp}, and $n,d\ge1$. Put
\[
\ell=n+1,\qquad M=\binom{n+d}{d},\qquad q=M+\ell .
\]
Let $V_{n,d}\subset\PP^{M-1}$ be the image of the $d$-uple Veronese embedding of $\PP^n$, given by all monomials of degree $d$. A \emph{Veronese variety} is a subvariety $g(V_{n,d})$ with $g\in\PGL_M(K)$.

\begin{theorem}\label{thm:main}
There is a dense open subset of $(\PP^{M-1})^q$ such that every $q$-tuple of points in it lies on at least one and at most finitely many Veronese varieties $g(V_{n,d})$.
\end{theorem}

In other words, a general $q$-tuple, meaning one in a dense Zariski-open subset, lies on a nonempty finite set of Veronese varieties. The number $q$ comes from a parameter count. The Veronese varieties form a family of dimension $\dim\PGL_M-\dim\PGL_\ell=M^2-\ell^2$, and asking a member to contain a prescribed point imposes $M-\ell$ expected conditions, the codimension of $V_{n,d}$. Since $M^2-\ell^2=q(M-\ell)$, for $d\ge2$ these balance at $q$ points. For $d=1$ both sides vanish: $V_{n,1}$ is the whole space $\PP^n$, the only Veronese variety, and it contains every tuple.

For $d\ge2$, Theorem~\ref{thm:main} can be stated in the language of \cite[Definition~A.3]{lp}; Appendix~\ref{app:hilbert} gives the deduction. That definition requires a subvariety of positive codimension, so it does not apply when $d=1$.

\begin{corollary}\label{cor:lp}
For all $n\ge1$ and $d\ge2$ the Veronese variety $V_{n,d}$ satisfies interpolation in the sense of \cite[Definition~A.3]{lp}. With the case $d=1$ above, the answer to \cite[Question~7.6]{lp} and \cite[Question~9.1.1]{thesis} is yes.
\end{corollary}

\paragraph{Prior work.} The question is also Question~6 of the first arXiv version of \cite{lp} (January 2016) and Question~9.1.1 of Landesman's thesis \cite{thesis}. For $n=1$ the statement is the rational normal curve fact recalled in \cite[\S1.2.1]{lp}, and for $d=1$ it is trivial. Coble proved that a general set of nine points of $\PP^5$ lies on a unique elliptic normal curve of degree six and on four quadratic Veronese surfaces \cite[Theorem~19]{coble}. Dolgachev gave a modern account of both statements, attributing them to Coble \cite[Theorem~5.2 and Lemma~5.6]{dolgachev}, and remarked that Coble's proof of one step ``uses a method which has not been justified so far'' \cite[Remark~5.5]{dolgachev}. Landesman and Patel reproved Coble's count as \cite[Theorem~5.6]{lp}, also in characteristic two, where there are two such surfaces. They proved that thirteen general points of $\PP^9$ lie on a cubic Veronese surface \cite[Theorem~6.1]{lp}, and on at least $630$ of them \cite[Remark~6.20]{lp}; Deopurkar and Patel proved that they lie on exactly $4246$ \cite[Theorem~1.2]{dp}. Landesman and Patel asked how many Veronese varieties pass through $q$ general points \cite[Question~7.7]{lp}, and Deopurkar and Patel restated this as \cite[Problem~1.1]{dp}. For $n$ odd and $d=2$, Shang proved that $q$ general points of $\PP^{M-1}_{\mathbb C}$ lie on at least $2^{n(n-1)}$ Veronese varieties \cite[Theorem~1.1]{shang}. Iwasaki gave another proof of Coble's theorem through a Goppa duality for surfaces \cite[Proposition~3.19]{iwasaki}. Landesman proved that ``smooth varieties of minimal degree satisfy interpolation'' \cite[Theorem~1.1]{minimal}; among Veronese varieties these are the linear embeddings ($d=1$), the rational normal curves and the quadratic Veronese surface.

\paragraph{What is new.} Theorem~\ref{thm:main} gives one proof for all $n$ and $d$. The previously open cases of existence that it settles are $d=2$ with $n\ge4$ even, and $d\ge3$ with $n\ge2$ apart from $(n,d)=(2,3)$. It gives no count. The number is known for rational normal curves and for $d=1$ (one), for quadratic Veronese surfaces (four, by Coble) and for cubic Veronese surfaces ($4246$, by Deopurkar and Patel). For quadratic Veronese varieties of odd dimension $n\ge3$, Shang's result is a lower bound. The number asked for in \cite[Question~7.7]{lp} and \cite[Problem~1.1]{dp} remains open in general, including for these. The configuration of Section~\ref{sec:config} is a union of two contact star configurations in the sense of Carlini, Catalisano, Favacchio and Guardo \cite[Definition~1.1]{ccfg}, one of them a natural lattice of Chung and Yao \cite{chungyao}. For $n=2$, \cite[Theorem~4.3]{ccfg} gives the Hilbert function of such a union on a conic, including that the values of forms of degree $d+1$ at our points satisfy a one-dimensional space of linear relations, and \cite[Conjecture~6.1]{ccfg} proposes the Hilbert function in higher dimension. What we add is explicit nonzero weights for this relation in every dimension and degree (Lemma~\ref{lem:relation}) and its use to prove that the differential of the incidence map is onto (Proposition~\ref{prop:onto}). Lean checks the linear algebra of Section~\ref{sec:differential} under three stated hypotheses, and Section~\ref{sec:verification} says exactly what is and is not machine-checked.

\section{Proof overview}
Let $U$ be an $\ell$-dimensional vector space, $S^e=\Sym^eU^*$ the space of forms of degree $e$ on $U$, and $W=(S^d)^*$, so $\dim W=M$. Evaluation gives the map $\nu\colon U\to W$, $\nu(x)(F)=F(x)$, whose projectivization is the $d$-uple Veronese embedding of $\PP(U)\cong\PP^n$ in $\PP(W)\cong\PP^{M-1}$. Consider
\[
\Phi\colon \GL(W)\times U^q\to W^q,\qquad (A;v_1,\ldots,v_q)\mapsto (A\nu(v_1),\ldots,A\nu(v_q)).
\]
The source has dimension $M^2+q\ell$ and the target $qM$. If the differential of $\Phi$ is surjective at one point, $\Phi$ is dominant, and projectivizing gives the existence half of Theorem~\ref{thm:main}. The finiteness half is then a dimension count using that the stabilizer of $V_{n,d}$ is $\PGL_\ell$.

We compute the differential at $(\mathrm{id};x_1,\ldots,x_q)$ for an explicit configuration. A covector annihilating its image consists of $q$ forms $G_i\in S^d$. Varying the matrix forces each vector $(G_i(w))_i$, for $w\in W$, into $\ker E$, where $E\colon K^q\to W$ is the evaluation map $c\mapsto\sum_ic_i\nu(x_i)$. Varying the points forces the gradient of $G_i$ to vanish at $x_i$. The configuration has one linear relation, with nonzero weights, among the values of forms of degree $d+1$ at its points. Applying this relation to $LF$, for a linear form $L$ and every form $F$ of degree $d$, gives one element of $\ker E$ for each $L$, and these span $\ker E$. So the $G_i$ are determined by $\ell$ forms of degree $d$. The gradient conditions then say that certain forms of degree $d$ vanish at the first $M$ points of the configuration, which are chosen so that only the zero form of degree $d$ vanishes there. Euler's identity then forces every $G_i$ to be zero. This last step divides by $d$, the one place where the characteristic enters.

Shang deduced interpolation for $d=2$ from the existence of $q$ distinct points of $V_{n,2}$ such that no nonzero section of its normal bundle vanishes at all of them \cite[Proposition~3.1]{shang}. Our criterion likewise concerns a single configuration, but it is a first-order condition on the parametrization, and the configuration is explicit for all $n$ and $d$.

\section{An explicit configuration}\label{sec:config}
Let $U$ be the space of polynomials in $z$ of degree at most $n$. The configuration has two parts. The first $M$ points are where $n$ of $n+d$ chosen hyperplanes of $\PP(U)$ meet; they determine forms of degree $d$ (Lemma~\ref{lem:cardinal}). The other $\ell$ points are where $n$ of $\ell$ further hyperplanes meet; they supply a weighted relation among the values of forms of degree $d+1$ (Lemma~\ref{lem:relation}). For example, for $n=1$ and $d=2$ and distinct scalars $t_1,t_2,t_3,a_1,a_2$, the points are the three linear polynomials $z-t_1,z-t_2,z-t_3$ and the two linear polynomials $z-a_2,z-a_1$.

In general, choose $n+d$ distinct elements $t_1,\ldots,t_{n+d}$ of $K$ and $\ell$ further distinct elements $a_1,\ldots,a_\ell$, different from all the $t_j$; for example $t_j=j$ and $a_s=-s$. Put
\[
T(z)=\prod_{j=1}^{n+d}(z-t_j),\qquad P(z)=\prod_{s=1}^{\ell}(z-a_s).
\]
For each $n$-element subset $I\subset\{1,\ldots,n+d\}$ and each $1\le s\le\ell$ define
\[
p_I=\prod_{j\in I}(z-t_j)\in U,\qquad u_s=\frac{P(z)}{z-a_s}\in U,\qquad Q_I(f)=\prod_{j\notin I}f(t_j)\quad(f\in U).
\]
Each $Q_I$ is a product of $d$ linear forms on $U$, so $Q_I\in S^d$. There are $\binom{n+d}{n}=M$ subsets $I$, so the $M+\ell=q$ points $p_I$ and $u_s$ form a configuration $x_1,\ldots,x_q$ of the right size. In the example above, $Q_{\{1\}}(f)=f(t_2)f(t_3)$.

The $p_I$ are the points of $\PP(U)$ cut out by $n$ of the $n+d$ hyperplanes $\{f:f(t_j)=0\}$, a natural lattice in the sense of Chung and Yao \cite{chungyao}. The $Q_I$ are its unnormalized Lagrange fundamental forms: $Q_I/Q_I(p_I)$ is the Chung--Yao fundamental polynomial of the node $p_I$ \cite[Theorem~2.1 and (2.4)]{calviphung}. Likewise each $u_s$ lies on $n$ of the $\ell$ hyperplanes $\{f:f(a_r)=0\}$. The hyperplane $\{f:f(t)=0\}$ is the osculating hyperplane at $[(z-t)^n]$ of the rational normal curve $t\mapsto[(z-t)^n]$ in $\PP(U)$, so the $p_I$ and the $u_s$ are two contact star configurations on this curve \cite[Definition~1.1]{ccfg}. For $d=1$ and $n\ge2$ they are the vertices of two simplices osculating this curve, and Caminata, Carlini and Schaffler proved that these $2n+2$ points lie on a rational normal curve \cite[Theorem~3.1]{ccs}.

\begin{lemma}\label{lem:cardinal}
For $n$-subsets $I\ne J$ we have $Q_I(p_J)=0$, while $Q_I(p_I)\ne0$. Hence the $Q_I$ form a basis of $S^d$, a form of degree $d$ vanishing at every $p_I$ is zero, and the vectors $\nu(p_I)$ form a basis of $W$.
\end{lemma}

\begin{proof}
If $I\ne J$ then some $j\in J$ lies outside $I$, and the factor $p_J(t_j)$ of $Q_I(p_J)$ vanishes. Also $Q_I(p_I)=\prod_{j\notin I}\prod_{i\in I}(t_j-t_i)\ne0$. The $M\times M$ matrix $(Q_I(p_J))$ is therefore diagonal with nonzero diagonal, which gives all three claims since $\dim S^d=M$.
\end{proof}

The first $M$ points already determine forms of degree $d$. The extra $\ell$ points supply a relation in degree $d+1$, with the following weights.

\begin{lemma}\label{lem:relation}
Put $\beta_s=T(a_s)/P'(a_s)$, $K_I=(-1)^d\prod_{j\notin I}P(t_j)$, and assign the weights $\lambda(p_I)=-K_I/Q_I(p_I)$ and $\lambda(u_s)=\beta_s$. All weights are nonzero, and $\sum_{i=1}^q\lambda(x_i)\,H(x_i)=0$ for every form $H$ of degree $d+1$ on $U$.
\end{lemma}

\begin{proof}
The weights are nonzero because the $t_j$ and $a_s$ are distinct and the two lists are disjoint. Fix $I$. Since $u_s(t_j)=P(t_j)/(t_j-a_s)$ and $I$ has $d$ complementary indices,
\[
T(a_s)=p_I(a_s)\prod_{j\notin I}(a_s-t_j)=(-1)^d p_I(a_s)\prod_{j\notin I}(t_j-a_s),
\qquad\text{so}\qquad
\beta_sQ_I(u_s)=\frac{K_I\,p_I(a_s)}{P'(a_s)} .
\]
Since $u_s(a_s)=P'(a_s)$ and $u_s(a_r)=0$ for $r\ne s$, Lagrange interpolation at $a_1,\ldots,a_\ell$ writes each $f\in U$ as $\sum_sf(a_s)u_s/P'(a_s)$. With $f=p_I$ this gives $\sum_s\beta_sQ_I(u_s)u_s=K_Ip_I$. For a linear form $L\in U^*$ we apply $L$ and use Lemma~\ref{lem:cardinal}:
\[
\sum_s\beta_sQ_I(u_s)L(u_s)+\sum_J\lambda(p_J)Q_I(p_J)L(p_J)=K_IL(p_I)-K_IL(p_I)=0 .
\]
So $\sum_i\lambda(x_i)H(x_i)=0$ for $H=Q_IL$. These products span $S^{d+1}$ because the $Q_I$ span $S^d$.
\end{proof}

\begin{lemma}\label{lem:kernel}
Let $E\colon K^q\to W$ be $c\mapsto\sum_ic_i\nu(x_i)$, and write $\lambda_i=\lambda(x_i)$. Then $E$ is onto and
\[
\ker E=\{(\lambda_iL(x_i))_{i=1}^q : L\in U^*\}.
\]
\end{lemma}

\begin{proof}
$E$ is onto by Lemma~\ref{lem:cardinal}, so $\dim\ker E=q-M=\ell$. For $L\in U^*$ and $F\in S^d$, Lemma~\ref{lem:relation} applied to $H=LF$ gives $\sum_i\lambda_iL(x_i)\nu(x_i)(F)=0$, so the right side lies in $\ker E$. The map $L\mapsto(\lambda_iL(x_i))_i$ is injective: if its value is zero then $L(u_s)=0$ for all $s$ because $\beta_s\ne0$, and the $u_s$ are a basis of $U$ (they are the Lagrange basis up to the scalars $P'(a_s)$). Both sides have dimension $\ell$.
\end{proof}

\section{The differential}\label{sec:differential}
For $x\in U$ write $D\nu_x\colon U\to W$ for the differential of $\nu$ at $x$. Under the identification $W^*=S^d$, a covector $G\in S^d$ satisfies $G(\nu(y))=G(y)$, so $G(D\nu_x h)=(\partial_hG)(x)$, the derivative of the form $G$ at $x$ in direction $h$.

\begin{proposition}\label{prop:onto}
The differential of $\Phi$ at $(\mathrm{id};x_1,\ldots,x_q)$,
\[
(B;h_1,\ldots,h_q)\longmapsto\bigl(B\nu(x_i)+D\nu_{x_i}h_i\bigr)_{i=1}^q,\qquad B\in\End(W),\ h_i\in U,
\]
is onto $W^q$.
\end{proposition}

\begin{proof}
Let $(G_1,\ldots,G_q)\in(S^d)^q=(W^q)^*$ annihilate the image. Taking $h=0$ and $B=w\otimes\phi$, that is $B(y)=\phi(y)w$, gives $\sum_i\phi(\nu(x_i))G_i(w)=0$ for all $w\in W$ and $\phi\in W^*$. So for each $w$ the vector $(G_i(w))_i$ lies in $\ker E$, and Lemma~\ref{lem:kernel} gives a unique $L_w\in U^*$ with $G_i(w)=\lambda_iL_w(x_i)$; uniqueness makes $w\mapsto L_w$ linear. Fix a basis $e_1,\ldots,e_\ell$ of $U$ with dual basis $X_1,\ldots,X_\ell$, and write $L_w=\sum_aF_a(w)X_a$ with $F_a\in W^*=S^d$. Then
\[
G_i=\lambda_i\sum_{a=1}^\ell X_a(x_i)\,F_a\qquad(1\le i\le q).
\]
Taking $B=0$ gives $(\partial_jG_i)(x_i)=0$ for every $i$ and $j$, where $\partial_j=\partial_{e_j}$. The coefficients $X_a(x_i)$ are constants, and $\lambda_i\ne0$, so the form
\[
H_j=\sum_{a=1}^\ell X_a\,\partial_jF_a\in S^d
\]
vanishes at every $x_i$, in particular at every $p_I$. By Lemma~\ref{lem:cardinal}, $H_j=0$ for all $j$. Euler's identity $\sum_jX_j\partial_jF_a=dF_a$ gives
\[
0=\sum_jX_jH_j=\sum_aX_a\sum_jX_j\partial_jF_a=d\sum_aX_aF_a .
\]
Since $d\ne0$ in $K$, the form $\Psi=\sum_aX_aF_a$ of degree $d+1$ is zero. Then $0=\partial_j\Psi=F_j+H_j=F_j$ for each $j$, so every $G_i$ vanishes. A linear map whose image has zero annihilator is onto.
\end{proof}

Appendix~\ref{app:coeff} gives the coefficient proof of this Euler step used in Lean.

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}
We use the theorem on the dimension of fibres in the following form \cite[Chapter~I, \S6.3, Theorem~1.25]{shafarevich}: if $f\colon X\to Y$ is a surjective morphism of irreducible varieties, every component of every fibre has dimension at least $\dim X-\dim Y$, with equality for all fibres over a dense open subset of $Y$. We also use that the local dimension of a scheme at a point is at most the dimension of its Zariski tangent space \cite[Corollary~11.15]{am}.

\paragraph{Existence.} The source $X=\GL(W)\times U^q$ of $\Phi$ is irreducible of dimension $M^2+q\ell$, and $\dim W^q=qM$. Let $Z$ be the closure of the image. By Chevalley's theorem the image contains a dense open subset $Z_0$ of $Z$. The points of $X$ where $d\Phi$ is onto form an open set, nonempty by Proposition~\ref{prop:onto}; it meets the dense open set $\Phi^{-1}(Z_0)$ in some point $\xi$. The fibre $F=\Phi^{-1}(\Phi(\xi))$ has Zariski tangent space $\ker d\Phi_\xi$ at $\xi$, of dimension $\dim X-qM$. Applying the fibre dimension theorem to $\Phi^{-1}(Z_0)\to Z_0$, we get $\dim X-\dim Z\le\dim_\xi F\le\dim X-qM$. Hence $Z=W^q$, and the image of $\Phi$ contains a dense open set $\Omega\subset W^q$.

The quotient map $\pi\colon(W\setminus0)^q\to\PP(W)^q$ is open, so $\pi(\Omega\cap(W\setminus0)^q)$ is a dense open subset of $\PP(W)^q$. If $w=\Phi(A;v)$ with all $w_i\ne0$, then each $v_i\ne0$ and $[w_i]=A[\nu(v_i)]$ lies on $A(V_{n,d})$. This proves existence.

\paragraph{The stabilizer.} Let $G=\PGL(W)$ and let $\rho\colon\PGL(U)\to G$ be the homomorphism with $\nu(hy)=\rho(h)\nu(y)$. If $\rho(h)=1$ then $h$ fixes every point of $\PP(U)$, as $\nu$ is injective there, so $h=1$; thus $H=\rho(\PGL(U))$ is a closed subgroup of dimension $\ell^2-1$. We claim $H$ is the stabilizer of $V=V_{n,d}$. Clearly $H$ preserves $V$. If $g(V)=V$, then $g$ induces an automorphism of $V\cong\PP^n$, which is $h$ for some $h\in\PGL(U)$ \cite[Example~II.7.1.1]{hartshorne}. Then $\rho(h)^{-1}g$ fixes $V$ pointwise. Since $V$ is irreducible and lies in no hyperplane (Lemma~\ref{lem:cardinal}), we can choose $M+1$ points of $V$ of which any $M$ are linearly independent, by avoiding finitely many hyperplanes at each choice. A projective transformation fixing such points is the identity, so $g=\rho(h)\in H$.

\paragraph{Finiteness.} Let $\Theta\colon G\times\PP(U)^q\to\PP(W)^q$ send $(g;y)$ to $(g\nu(y_i))_i$. Its source is irreducible of dimension $M^2-1+qn$ and its target has dimension $q(M-1)$. Their difference is $M^2-1-q(M-\ell)=\ell^2-1$. By existence $\Theta$ is dominant, so its image contains a dense open set $Y_0$. Applying the fibre dimension theorem to $\Theta^{-1}(Y_0)\to Y_0$, there is a dense open $Y_1\subset Y_0$ over which every fibre has dimension $\ell^2-1$. Fix $w\in Y_1$ and a Veronese variety $g(V)$ containing every $w_i$. The set
\[
C_{g(V)}=\{(g';y)\in\Theta^{-1}(w): g'(V)=g(V)\}
\]
is $\mathrm{pr}_1^{-1}(gH)$, where $\mathrm{pr}_1\colon\Theta^{-1}(w)\to G$ is the first projection, since $g'(V)=g(V)$ exactly when $g'\in gH$. It is closed in the fibre because $gH$ is closed in $G$. For $g'\in gH$ every $w_i$ lies on $g'(V)$, so $g'\mapsto(g';\nu^{-1}(g'^{-1}w_1),\ldots,\nu^{-1}(g'^{-1}w_q))$ is a morphism $gH\to C_{g(V)}$, as $\nu\colon\PP(U)\to V$ is an isomorphism, and it is inverse to $\mathrm{pr}_1$ on $C_{g(V)}$. So $C_{g(V)}\cong gH$ is irreducible of dimension $\ell^2-1$, hence an irreducible component of $\Theta^{-1}(w)$. Distinct Veronese varieties give disjoint sets $C_{g(V)}$, and the fibre has finitely many components. This proves Theorem~\ref{thm:main}. \qed

\begin{remark}
Characteristic zero enters only in Proposition~\ref{prop:onto}, whose Euler step divides by $d$; distinct $t_j$ and $a_s$ exist over any algebraically closed field. We state no result in positive characteristic. When the characteristic divides $d$, Euler's identity gives $D\nu_x(x)=d\,\nu(x)=0$, and the Euler step of Proposition~\ref{prop:onto} fails. Interpolation can still hold then: \cite[Theorem~5.6]{lp} covers $(n,d)=(2,2)$ in characteristic two.
\end{remark}

\section{Verification}\label{sec:verification}
\paragraph{Formal verification.} Lean~4 with Mathlib checks Proposition~\ref{prop:onto}, for the affine map $\Phi$ in monomial coordinates over $\mathbb Q$, as a consequence of three hypotheses on a configuration. The hypotheses are Lemma~\ref{lem:cardinal} (injectivity of evaluation on forms of degree $d$), Lemma~\ref{lem:kernel} (the description of $\ker E$), and the nonvanishing of the weights in Lemma~\ref{lem:relation}. The file \texttt{Challenge.lean} states the result with Mathlib's multivariate polynomials, \texttt{MvPolynomial.eval} and \texttt{MvPolynomial.pderiv}. In it $A$ indexes coordinates on $U$, $B$ the monomials of degree $d$ and $I$ the points:
\begin{quote}
\texttt{theorem veronese\_tangent\_surjective}: let $A$, $B$, $I$ be finite types with $A$ nonempty, let $d\ne0$, and let $e$ be a bijection from $B$ to the exponent vectors $\beta\colon A\to\mathbb N$ with $\sum_a\beta_a=d$. Let $x\colon I\to(A\to\mathbb Q)$ be points and $w\colon I\to\mathbb Q$ nonzero weights. Suppose that every $g\colon B\to\mathbb Q$ with $\sum_bg_b\,x_i^{e(b)}=0$ for all $i$ is zero, and that every $u\colon I\to\mathbb Q$ with $\sum_iu_i\,x_i^{e(b)}=0$ for all $b$ has the form $u_i=w_i\sum_af_a\,x_{i,a}$ for some $f\colon A\to\mathbb Q$ and every $i$. Then for every $y\colon I\times B\to\mathbb Q$ there are $C\colon B\times B\to\mathbb Q$ and $h\colon I\times A\to\mathbb Q$ with
\[
\sum_{c\in B}C_{b,c}\,x_i^{e(c)}+\sum_{j\in A}h_{i,j}\,\bigl(\partial_jX^{e(b)}\bigr)(x_i)=y_{i,b}\qquad\text{for all }i\in I,\ b\in B.
\]
\end{quote}
In these coordinates $\nu(x)=(x^{e(b)})_b$, so the left side is the differential of $\Phi$ at $(\mathrm{id};x)$ applied to $(C;h)$, and the conclusion is Proposition~\ref{prop:onto} over $\mathbb Q$. The theorem uses the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound} only. Lean does not check Lemmas~\ref{lem:cardinal}--\ref{lem:kernel} for the configuration of Section~\ref{sec:config}, the passage from $\mathbb Q$ to $K$, or Section~\ref{sec:proof}, including the passage from $\Phi$ to the projective statement; these are proved in writing above. For the passage to $K$, take $t_j=j$ and $a_s=-s$: then the points and weights are rational, the Jacobian matrix of $\Phi$ at the configuration has rational entries in the monomial bases, and its rank is the same over $K$. This one rational configuration suffices for Theorem~\ref{thm:main} over every algebraically closed field of characteristic zero. Appendix~\ref{app:lean} describes the Lean files.

\paragraph{Computational checks.} Two independent exact programs, using only the Python standard library, check the configuration of Section~\ref{sec:config} with $t_j=j$ and $a_s=-s$ for the seven pairs $(n,d)$ of Appendix~\ref{app:checks}. The first checks the relation of Lemma~\ref{lem:relation} over $\mathbb Q$ on every monomial of degree $d+1$, checks Lemma~\ref{lem:cardinal} by a nonzero determinant, and finds a nonzero maximal minor of the Jacobian of $\Phi$ modulo $65521$. The second rebuilds the points from elementary symmetric functions and recomputes each minor; since the entries are integers, these minors are nonzero over $\mathbb Q$. Two kinds of degenerate configuration, one with a repeated point and one with a point moved onto a line through $d+1$ of the $p_I$, lose rank as Appendix~\ref{app:checks} describes. The checks take well under a second, and the Lean build under a minute once Mathlib is installed; the README accompanying the paper's files gives the commands for both.

\begin{appendices}
\section{Interpolation in the sense of Landesman and Patel}\label{app:hilbert}
Let $d\ge2$ and $V=V_{n,d}\subset\PP^{M-1}$, so that $V$ has positive codimension $M-\ell$. (For $d=1$, $V$ is the whole space, \cite[Definition~A.3]{lp} requires $0\le r<\operatorname{codim}V=0$ and so does not apply, and Theorem~\ref{thm:main} says only that every tuple lies on $V$.) From the Euler sequence restricted to $V\cong\PP^n$, where $\mathcal O_V(1)=\mathcal O_{\PP^n}(d)$, we get $h^0(T_{\PP^{M-1}}|_V)=M\cdot M-1$ and $h^1(T_{\PP^{M-1}}|_V)=0$. Since $H^i(\PP^n,T_{\PP^n})=0$ for $i>0$ and $h^0(T_{\PP^n})=\ell^2-1$, the normal sheaf $N_V$ has $h^1(N_V)=0$ and $h^0(N_V)=M^2-\ell^2$. So $[V]$ is a smooth point of the Hilbert scheme and lies on a unique component $H_V$, of dimension $M^2-\ell^2$. The orbit of $[V]$ under $\PGL_M$ has the same dimension, by the stabilizer computation in Section~\ref{sec:proof}, so it is dense in $H_V$.

Now $\operatorname{codim}V=M-\ell>0$ and $\dim H_V=q(M-\ell)+0$, so \cite[Definition~A.3]{lp} applies with $q$ as above and $r=0$, which satisfies $0\le r<\operatorname{codim}V$. The sequence $((\operatorname{codim}V)^q,0)$ asks for $q$ linear spaces of dimension $(M-1)-n-(M-\ell)=0$, that is, $q$ points, and one linear space of dimension $M-\ell$, which meets every member of $H_V$ by dimension. Condition~(3) of \cite[Theorem~A.7]{lp} asks that the incidence between members of $H_V$ and such tuples project dominantly to the product of $(\PP^{M-1})^q$ and the Grassmannian of $(M-\ell)$-planes. Because the last plane meets every member, the image of this projection is the image of the point incidence in $(\PP^{M-1})^q$ times the whole Grassmannian. So condition~(3) holds once the point incidence projects dominantly to $(\PP^{M-1})^q$, and Theorem~\ref{thm:main} gives this already for the members in the orbit. The theorem applies since $V$ is integral and lies on a unique component of the Hilbert scheme, and its equivalence (1)$\Leftrightarrow$(3) gives Corollary~\ref{cor:lp}.

\section{The Euler step in coefficients}\label{app:coeff}
This is the form of the last step of Proposition~\ref{prop:onto} proved in Lean. Write $F_a=\sum_{|\beta|=d}F_a(\beta)X^\beta$. Fix an exponent $\alpha$ with $|\alpha|=d+1$, let $S=\{a:\alpha_a>0\}$, and for $a\in S$ put $c_a=F_a(\alpha-e_a)$ and $C=\sum_{a\in S}c_a$. Since $\partial_jX^{\alpha-e_a}=(\alpha_j-\delta_{aj})X^{\alpha-e_a-e_j}$, the coefficient of $X^{\alpha-e_j}$ in $H_j$ is
\[
g_j=\sum_{a\in S}(\alpha_j-\delta_{aj})c_a=\alpha_jC-c_j\qquad(j\in S).
\]
Summing over $j\in S$ gives $\sum_jg_j=(d+1)C-C=dC$. So if all $g_j=0$ then $C=0$ and then every $c_j=0$. The matrix of $c\mapsto g$ is $\alpha\mathbf 1^{\mathsf T}-\mathrm{Id}$ on $S$, of determinant $(-1)^{|S|-1}d$. Each coefficient $F_a(\beta)$ is $c_a$ for $\alpha=\beta+e_a$, so all $F_a$ vanish. Lean's \texttt{VeroneseEuler.all\_coefficients\_zero} proves this for any finite index type and any $d\ne0$, with exponents in $\mathbb N$ and truncated subtraction, including coordinates outside $S$.

\section{The Lean files}\label{app:lean}
The project pins Lean~4.34.0 and Mathlib. \texttt{VeroneseEuler.lean} proves the coefficient identity $g_j=\alpha_jC-c_j$ and \texttt{all\_coefficients\_zero}. The file \texttt{ConfigurationTangent.lean} defines the differential as a $\mathbb Q$-linear map from pairs $(C,h)$ to functions on $I\times B$ and proves \texttt{VeroneseConfig.tangent\_surjective}: the three hypotheses, with a compatibility identity between evaluation and differentiation of monomials, imply surjectivity. Its proof follows Proposition~\ref{prop:onto}: it tests a covector on each matrix unit and each point direction, writes its coefficients through the kernel hypothesis, applies injectivity of evaluation to each $H_j$ and then the Euler step. \texttt{MonomialTangent.lean} proves the compatibility identity for monomials, including zero exponents and zero coordinates, and states \texttt{VeroneseConfig.monomial\_tangent\_surjective}. \texttt{Challenge.lean} deduces the statement in Section~\ref{sec:verification} from it and checks the axioms of the three headline theorems.

\section{Finite checks}\label{app:checks}
For the configuration with $t_j=j$ and $a_s=-s$, the Jacobian of $\Phi$ at $(\mathrm{id};x)$ has $qM$ rows and $M^2+q\ell$ columns. The table lists a nonzero maximal minor modulo $p=65521$, so each Jacobian has full row rank $qM$ over $\mathbb Q$.
\begin{center}
\begin{tabular}{rrrrr}
$n$ & $d$ & rows $qM$ & columns & minor mod $p$\\\hline
1&3&24&28&3437\\
2&1&18&27&8\\
2&2&54&63&45923\\
2&3&130&139&26576\\
2&4&270&279&46415\\
3&2&140&156&10351\\
3&3&480&496&25540
\end{tabular}
\end{center}
Two kinds of degenerate configuration lose rank. Replacing a point $u_s$ by a second copy of another point $u_r$ gives rank at most $qM-(M-\ell)$: after subtracting the row block of $u_r$ from that of its copy, the new block is nonzero only in the columns of the two point directions, where it has rank at most $\ell$.

For $n\ge2$, fix an $(n-1)$-subset $J\subset\{1,\ldots,n+d\}$. The $d+1$ points $p_I$ with $I\supset J$ lie on a line $L$; move the last point $u_\ell$ to a point of $L$ distinct from them. Forms of degree $d$ restrict to a space of dimension $d+1$ on $L$, so their values at these $d+2$ points of $L$ satisfy a nonzero linear relation $c$; extend $c$ by zero to all $q$ points. For each form $F$ of degree $d$ vanishing to order two along $L$, the covector $(c_iF)_i$ annihilates the image of the differential: on $(B;0)$ it gives $\sum_ic_i\,(F\circ B)(\nu(x_i))=0$, since $F\circ B\in W^*=S^d$ is a form of degree $d$, and on $(0;h)$ it gives $\sum_ic_i(\partial_{h_i}F)(x_i)=0$, since the gradient of $F$ vanishes along $L$. The map $F\mapsto(c_iF)_i$ is injective, so the rank is at most $qM$ minus the dimension of this space of forms, which is $M-(d+1)-(n-1)d$.

Both statements are upper bounds on the rank for all $n$ and $d$. For the pairs in the following table, a nonzero minor modulo $p$ gives the matching lower bound, so the ranks are exactly as listed; for other pairs we claim only the upper bounds.
\begin{center}
\begin{tabular}{lrrr}
$(n,d)$ & valid & repeated point & point on the line\\\hline
$(1,3)$ & 24 & 22 & --\\
$(2,4)$ & 270 & 258 & 264\\
$(3,3)$ & 480 & 464 & 470
\end{tabular}
\end{center}
\end{appendices}


\begin{thebibliography}{99}\small
\bibitem{am} M.~F. Atiyah and I.~G. Macdonald, \emph{Introduction to Commutative Algebra}, Addison-Wesley, 1969.
\bibitem{calviphung} J.-P. Calvi and V.~M. Phung, On the continuity of multivariate Lagrange interpolation at natural lattices, \emph{LMS J. Comput. Math.} 16 (2013), 45--60. \url{https://doi.org/10.1112/S1461157013000016}
\bibitem{ccs} A.~Caminata, E.~Carlini and L.~Schaffler, Simplices osculating rational normal curves, arXiv:2404.03922v1, 2024. \url{https://arxiv.org/abs/2404.03922v1}
\bibitem{ccfg} E.~Carlini, M.~V. Catalisano, G.~Favacchio and E.~Guardo, Rational normal curves and Hadamard products, arXiv:2102.05128v1, 2021. \url{https://arxiv.org/abs/2102.05128v1}
\bibitem{chungyao} K.~C. Chung and T.~H. Yao, On lattices admitting unique Lagrange interpolations, \emph{SIAM J. Numer. Anal.} 14 (1977), 735--743. \url{https://doi.org/10.1137/0714050}
\bibitem{coble} A.~B. Coble, Associated sets of points, \emph{Trans. Amer. Math. Soc.} 24 (1922), 1--20. \url{https://doi.org/10.1090/S0002-9947-1922-1501210-8}
\bibitem{dp} A.~Deopurkar and A.~Patel, Counting 3-uple Veronese surfaces, arXiv:2411.14232v1, 2024. \url{https://arxiv.org/abs/2411.14232v1}
\bibitem{dolgachev} I.~V. Dolgachev, On certain families of elliptic curves in projective space, arXiv:math/0205197v2, 2002. \url{https://arxiv.org/abs/math/0205197v2}
\bibitem{hartshorne} R.~Hartshorne, \emph{Algebraic Geometry}, Graduate Texts in Mathematics 52, Springer, 1977.
\bibitem{iwasaki} H.~Iwasaki, Goppa duality for surfaces, arXiv:2510.11951v1, 2025. \url{https://arxiv.org/abs/2510.11951v1}
\bibitem{minimal} A.~Landesman, Interpolation of varieties of minimal degree, \emph{Int. Math. Res. Not. IMRN} 2018, no.~13, 4063--4083. \url{https://doi.org/10.1093/imrn/rnx010}
\bibitem{thesis} A.~Landesman, \emph{Interpolation in algebraic geometry}, undergraduate thesis advised by J.~Harris and A.~Patel, arXiv:1605.01117v1, 2016. \url{https://arxiv.org/abs/1605.01117v1}
\bibitem{lp} A.~Landesman and A.~Patel, Interpolation problems: del Pezzo surfaces, \emph{Ann. Sc. Norm. Super. Pisa Cl. Sci. (5)} 19 (2019), 1389--1428. \url{https://doi.org/10.2422/2036-2145.201702_019}; first version arXiv:1601.05840v1, 2016.
\bibitem{shafarevich} I.~R. Shafarevich, \emph{Basic Algebraic Geometry 1}, 3rd ed., Springer, 2013.
\bibitem{shang} R.~Shang, Interpolation for degree 2 Veroneses of odd dimension, arXiv:2411.16672v1, 2024. \url{https://arxiv.org/abs/2411.16672v1}
\end{thebibliography}
\end{document}